\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.02in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{enumitem}
\usepackage[hyphens]{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{
  pdftitle={Single-Sample Priority Flows for Vertex-Weighted Online Stochastic Matching},
  pdfauthor={Huimin Zheng},
  pdfsubject={Online algorithms and stochastic matching},
  pdfkeywords={online matching, Poisson arrivals, posterior sampling, competitive analysis}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\setlist{itemsep=2pt,topsep=4pt}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\Exp}{\mathrm{Exp}}
\newcommand{\Pois}{\mathrm{Pois}}
\newcommand{\one}{\mathbf 1}
\newcommand{\law}{\mathcal F}
\newcommand{\pos}[1]{(#1)_{+}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ee}{\varepsilon}
\newcommand{\cratio}{c_\star}

\title{\bfseries Single-Sample Priority Flows for\\
Vertex-Weighted Online Stochastic Matching}
\author{Huimin Zheng}
\date{December 18, 2026}

\begin{document}
\maketitle
\begin{abstract}
We study online bipartite matching with independent Poisson arrivals and
nonnegative offline vertex weights. For explicitly listed rational rates, we
give a randomized algorithm with expected reward at least
$(1-e^{1-e}-\varepsilon)$ times the expected maximum weight of a matching on
the realized arrivals. It uses $O(1/\varepsilon)$ time intervals, one
posterior demand vector and one minimum-cost flow per interval, and polynomial
work in the input length, $1/\varepsilon$, and the realized arrival count. A
fixed priority order bounds the second moment of each offline allocation by
twice its mean. This controls the loss from using one draw in place of a
conditional expectation, even for vertices with arbitrarily small expected
allocation. A separate unweighted algorithm needs only the total nonempty
arrival rate and independent samples of the neighborhood law. Its sample count
is polynomial in the number of offline vertices, the numerical rate, and
$1/\varepsilon$, with no dependence on the support size. The vertex-weighted
algorithm also gives a guarantee of $1-e^{1-e}-\varepsilon-O(n^{-1/2})$ for
$n$ independent draws from a common explicit law.
\end{abstract}

\section{Introduction}

In online stochastic matching, a policy must match or reject each
request before it sees the next one. The benchmark is the best
matching in hindsight. We consider two ways of specifying the input.
In the first, every possible neighborhood has a known rate and the
reward may depend on the offline vertex. In the second, only the
total rate is given and the policy can draw independent training
samples before the process starts. We treat this second problem
with unit rewards.

\paragraph{What is already known.}
The common-distribution model dates to Feldman, Mehta, Mirrokni, and
Muthukrishnan~\cite{FMMM09}. Huang, Shu, and Yan~\cite{HSY22} obtained
a $0.716$ guarantee for both unweighted and offline vertex-weighted
matching. Chierichetti, Giacchini, Panconesi, and Vattani~\cite{CGPV25}
gave the upper bound $\cratio=1-e^{1-e}=0.8206259\ldots$.
D\"utting, Feldman, and Molina (DFM)~\cite{DFM26} matched it for
unweighted Poisson arrivals using continuous posterior allocation.
Their revised paper~\cite[Theorem 6.5]{DFMv2} also gives a
polynomial-time balanced-flow algorithm attaining $\cratio$ exactly
for unweighted matching under both known Poisson and fixed-count
i.i.d.\ arrivals. Xu~\cite[Theorem 3 and Corollary 1]{Xu26}
analyzes a completion-only balanced flow for unweighted Poisson
arrivals in the real-arithmetic model, with a stronger guarantee
when all positive rates are integral.

The constant also has a vertex-weighted interpretation.
DFM's coordinatewise posterior guarantee and weighted offline identity
\cite[Proposition 4.5 and Theorem H.1]{DFMv2} imply the factor
$\cratio$ for nonnegative vertex weights by using a weighted-optimal
offline reference and summing with those weights. Xu~\cite[p.~9]{Xu26}
makes this implication explicit. Computing that continuous posterior
policy and implementing a balanced flow are different tasks.
For example, consider a single neighborhood with two vertices of
weights $1$ and $0$ and total rate $\lambda$. The unweighted balanced
rule initially splits the flow equally. Its ratio to the weighted
benchmark is $1-\lambda/(2(e^\lambda-1))$, which tends to $1/2$ as
$\lambda$ decreases to zero.

\paragraph{Our approach.}
We study a discretization of posterior allocation that uses a
single sample at each boundary. It computes a priority flow on
all vertices, then uses its routing on the currently unmatched
vertices until the next boundary. The flow computation uses the
order of the weights, including a fixed order for ties. This gives
a finite-bit implementation within $\varepsilon$ of $\cratio$
for vertex weights. For unit rewards we also give a sample-access
policy that can route neighborhoods absent from the training sample.
The latter policy has additional work to construct mixtures of
priority lists. Neither policy improves the exact unweighted
known-law ratio of~\cite{DFMv2}.

\paragraph{Models.}
Let \([m]=\{1,\ldots,m\}\) be the offline vertex set. A request type
is a neighborhood \(S\subseteq[m]\). For the Poisson model,
each type has an independent Poisson process of rate \(\lambda_S\ge0\) on
\([0,1]\). An accepted request uses one currently unmatched vertex in \(S\).
Matching vertex \(i\) earns \(w_i\ge0\), independently of the type.
The unweighted model has \(w_i=1\). Let \(\ALG\) be the expected reward of
the policy and \(\OPT\) the expected maximum matching reward on the realized
sequence. For explicitly given laws we take the positive rates and all weights
to be rationals encoded in binary. The accuracy parameter is a positive
rational whose encoding counts toward the input length. The algorithm has access to a clock for the interval indices
and processes arrivals in their observed order. Empty requests can be
ignored in the Poisson model.
In the sample-access model the algorithm is given the total rate \(L\)
of nonempty requests and can sample their neighborhood distribution before
online arrivals begin. Samples are independent of the online arrivals.

\begin{theorem}[Explicit arrival laws]\label{thm:explicit}
For every rational \(\ee\in(0,1/2)\), there is a randomized online algorithm for
vertex-weighted Poisson matching with \(\ALG\ge(\cratio-\ee)\OPT\).
It uses \(O(1/\ee)\) minimum-cost flow calls on networks of polynomial size.
Its total work is polynomial in the encoded instance, \(1/\ee\), and the
number of realized arrivals. In particular, the bit complexity of each flow
and the work per arrival are polynomial in the bit length of the rates,
including when those rates are very small or very large.
The policy reads only \(\log_2 K\) time bits per arrival, where \(K\) is
the number of intervals.
\end{theorem}

\begin{corollary}[A fixed number of arrivals]\label{cor:iid}
For rational \(\ee\in(0,1/2)\) and \(n\ge1\) i.i.d.\ arrivals from an explicitly given rational law,
there is a randomized polynomial-time policy for vertex-weighted matching
with
\[
 \ALG_n \ge \left(\cratio-\ee-(1+\cratio)\frac{e^{-n}n^n}{n!}\right)\OPT_n .
\]
Taking \(\ee=1/\lceil\sqrt n\rceil\) for \(n>4\) gives a lower bound
converging to \(\cratio\) with polynomial work in \(n\) and the input length.
\end{corollary}

\begin{theorem}[Sample access]\label{thm:oracle}
For rational \(\ee\in(0,1/2)\) and unweighted Poisson matching with a known rational total nonempty rate
\(L>0\), the guarantee \(\ALG\ge(\cratio-\ee)\OPT\) can be obtained with
\[
 O\!\left(
 \frac{\max\{1,L\}^{2}\,m^{4}}{\ee^{2}}
 \bigl(m+\log(1/\ee)\bigr)
 \right)
\]
independent samples of the nonempty neighborhood law. The work is polynomial
in the displayed parameters, the bit lengths of \(L\) and \(\ee\), and the number of
realized arrivals. The guarantee averages over the input samples and policy
randomness.
\end{theorem}

The number of intervals in Theorem~\ref{thm:explicit} depends on
the accuracy. The balanced rules of~\cite{DFMv2,Xu26} instead use
at most $m+1$ routings in the unweighted setting and do not require
a grid clock. The single sample in our title refers to a demand vector
per interval. The training samples in Theorem~\ref{thm:oracle} are
separate. Access to such samples also distinguishes this model from
DFM's unknown-law lower bound~\cite[Theorem J.1]{DFMv2}, where the
online policy must learn from its arrivals. All our ratios use the
expected offline optimum. The hardness result of Teng and
Yang~\cite{TY26} concerns approximation of the instance-specific
optimal online value for known i.i.d.\ arrivals.

\paragraph{Related algorithms.}
Manshadi, Oveis Gharan, and Saberi~\cite{MOGS11} estimate edge statistics
of offline optima by Monte Carlo sampling and obtain a \(0.702\) ratio.
Tang, Wu, and Wu~\cite{TWW22} condition offline statistics on arriving
types and obtain a \(0.704\) integral ratio for i.i.d.\ arrivals in the
vertex-weighted model. Our comparison policy is the posterior allocation rule of
\cite[Section 4]{DFMv2}. We quantify the joint loss from replacing its
conditional mean by one draw and holding the resulting routing fixed.
The single-vertex example in Section~\ref{sec:policy} shows that the
order of the resulting interval loss is sharp for this policy.

\paragraph{Proof outline.}
The posterior matching framework of~\cite{KMPS26} uses conditional
expectations of hindsight allocations to guide online decisions.
Its Appendix B also analyzes a single posterior action draw in
integral load balancing with a \(p\)-supermodular load objective.
The Poisson--exponential correspondence of~\cite{DFM26} replaces
request counts by deterministic type supplies and unit vertex capacities by
independent unit-exponential demands. We use this correspondence with
priority-ordered flows. In a priority flow, the offline allocation to each
job is its demand truncated at a threshold independent of that demand.
For an exponential variable, this gives a relative second-moment bound
even when the expected allocation is arbitrarily small.
An exact one-interval potential identity then controls the cost of using
one sample and holding its rates fixed. The error from approximating the
service rates enters linearly. This also permits finite-bit arithmetic and
empirical estimation of the arrival law.

\section{Coverage polymatroids and priority flows}\label{sec:flow}

For \(A\subseteq[m]\), let
\[
 \Lambda(A)=\sum_{S:S\cap A\ne\varnothing}\lambda_S,\qquad L=\Lambda([m]).
\]
Write \(x(A)=\sum_{i\in A}x_i\), and let
\(P_\lambda=\{x\ge0: x(A)\le\Lambda(A)\ \text{for all }A\subseteq[m]\}\).
A vector \(x\) belongs to \(P_\lambda\) exactly when it can be routed
by a nonnegative type-to-vertex flow \(f_{iS}\) with
\(\sum_{i\in S}f_{iS}\le\lambda_S\) and
\(\sum_{S\ni i}f_{iS}=x_i\).
To see this, put the type capacities on arcs from a source to type nodes,
connect each type to its neighbors, and cap the vertex-to-sink arcs at
\(x_i\). For a fixed set \(B\) of vertices on the sink side, a minimum
cut pays \(\Lambda(B)+x([m]\setminus B)\). The max-flow min-cut theorem
gives the characterization.

For demand caps \(z\ge0\), the maximum total allocation to vertices in
\(A\) is therefore
\begin{equation}
 r_z(A)=\min_{B\subseteq A}\{\Lambda(B)+z(A\setminus B)\}.
 \label{eq:rank}
\end{equation}
The function \(r_z\) is normalized, monotone, and submodular.
Monotonicity follows from its flow interpretation. For submodularity,
take minimizing sets \(B\subseteq A\) and \(D\subseteq C\) for the two
ranks \(r_z(A)\) and \(r_z(C)\). Evaluate the ranks of \(A\cup C\) and
\(A\cap C\) at \(B\cup D\) and \(B\cap D\). The demand terms sum to the
same value, and the coverage terms can only decrease by submodularity
of \(\Lambda\). The feasible region \(P_\lambda\cap\{x:x\le z\}\) is
the polymatroid with rank \(r_z\), since any vector with the \(r_z\)
bound also satisfies the coverage and demand bounds, and vice versa.

Fix a priority order, written as \(1,\ldots,m\) after relabeling. Let
\(A_i=[i]\), with \(A_0=\varnothing\), and define
\begin{equation}
 Y_i(z)=r_z(A_i)-r_z(A_{i-1}).
 \label{eq:priority}
\end{equation}
This vector is feasible by the diminishing returns inequality. For each
subset, summing its greedy increments over that subset gives at most the
rank obtained by adding only the subset's elements. The vector saturates
all prefix ranks. Accordingly, for any nonnegative weights nonincreasing
in the chosen order, it maximizes the weighted total by summation by
parts over the prefixes.
One minimum-cost flow produces \(Y(z)\) and its routing simultaneously.
Give vertex \(i\) a strictly decreasing positive integer priority reward,
send \(L\) units, and allow unused flow to take a direct zero-cost
source-to-sink arc. The weighted objective with strict priorities forces
all prefix ranks to saturate, which determines the allocation vector.

\begin{lemma}[Priority truncation and stability]\label{lem:priority}
Let \(Z_i\) be independent \(\Exp(1)\) variables. The priority allocation
satisfies
\begin{equation}
 \E[Y_i(Z)^2]\le 2\E[Y_i(Z)] \qquad(i\in[m]).
 \label{eq:moment}
\end{equation}
If \(\widehat\Lambda\) is another coverage function with
\(\sup_A|\widehat\Lambda(A)-\Lambda(A)|\le\gamma\), then the corresponding
priority allocations in the same order satisfy
\begin{equation}
 |\widehat Y_i(z')-Y_i(z)|\le 2\gamma+2\norm{z'-z}_1 .
 \label{eq:stable}
\end{equation}
\end{lemma}
\begin{proof}
In \eqref{eq:rank} for \(A_i\), split the minimization according to whether
\(i\) belongs to \(B\). The two minima are \(z_i+r_z(A_{i-1})\) and
a number \(a_i\) independent of \(z_i\). Monotonicity of \(r_z\), applied
with \(z_i=0\), gives \(a_i\ge r_z(A_{i-1})\). Thus
\(Y_i(z)=\min\{z_i,a_i-r_z(A_{i-1})\}\). Conditional on all demands except
\(Z_i\), the threshold \(d=a_i-r_Z(A_{i-1})\) is fixed and nonnegative.
For \(X\sim\Exp(1)\),
\[
\E[\min(X,d)^2]=2\bigl(1-(1+d)e^{-d}\bigr)
 \le 2(1-e^{-d})=2\E[\min(X,d)].
\]
Taking expectations proves \eqref{eq:moment}. Any term of the minimum
in \eqref{eq:rank} changes by at most \(\gamma+\norm{z'-z}_1\).
Applying this to the two prefixes proves \eqref{eq:stable}.
\end{proof}

\paragraph{The benchmark.}
Take the order in \eqref{eq:priority} to be nonincreasing in \(w_i\).
Fix that order once, including a fixed tie-breaking order for equal weights.
The offline part of Poisson--exponential duality~\cite[Theorems 3.1 and H.1]{DFMv2} gives
\begin{equation}
 \OPT=\E\!\left[\sum_i w_iY_i(Z)\right].
 \label{eq:offline}
\end{equation}
Appendix~\ref{app:offline} gives a self-contained derivation of the
vertex-weighted form used here.

\section{A discrete posterior policy}\label{sec:policy}

Let \(K\) be a power of two, \(\tau=1/K\), and \(t_j=j\tau\) for
\(j=0,\ldots,K\). An auxiliary scheduler with demands \(Z_i\) selects
rates \(\rho_i\) at \(t_j\) from its past observations and fresh randomness.
Only unfinished jobs receive service. A job runs at its selected rate
until completion or the next boundary, and any freed rate is unused
until that boundary. Let \(H_i(t)\) denote the accumulated service.

At \(t_j\), the observed history \(\law_j\) comprises the earlier rates,
policy randomness used to select them, and the sets of jobs finishing
in each previous interval. For an unfinished job, the service
\(h=H_i(t_j)\) is the sum of its previous interval budgets. Its demand,
given \(\law_j\), has the law \(h+\Exp(1)\).
For a job that finished during an earlier interval, let \(h\) be the
service at the start of that interval and \(a\) its budget for the interval.
Its conditional demand is \(h+E_a\), where \(E_a\) is a unit exponential
conditioned to lie in \([0,a]\). The \(m\) conditional coordinates are
independent. Indeed, conditional on the previous observations and the
fresh randomness that fixes the next rates, the next completion set
tests an individual deterministic budget against each independent
unfinished demand. Conditioning on these coordinatewise tests preserves
independence. A noncompletion shifts the lower endpoint, and a completion
fixes the two endpoints for that job. The latter interval receives no
further demand tests. A zero budget yields a noncompletion almost surely.

Let \(\widetilde Z\) be a fresh draw from this conditional law and
write \(V_i=Y_i(\widetilde Z)\). The ideal policy chooses
\(\rho_i=V_i\) for unfinished jobs. In the matching implementation it
computes a routing \(f\) of \(Y(\widetilde Z)\) on the full vertex set,
including the jobs that have finished. Each arrival of type \(S\)
is independently assigned label \(i\) with probability \(f_{iS}/\lambda_S\)
for unfinished \(i\in S\), with the remaining probability assigned a null
label. The first label \(i\) in the interval matches that vertex, and
subsequent labels \(i\) are rejected. The same construction applies to
any fixed subprobability routing to unfinished vertices.

Conditional on the past and the chosen routing, the labeled arrival
processes are independent Poisson processes with rates \(\rho_i\).
The matching policy discards the times of the first labels within the
interval when updating its state. The set of vertices newly matched
in the interval has the law of the scheduler's completion set,
with independent probabilities \(1-e^{-\tau\rho_i}\) for currently
unmatched vertices. This identifies the two observation processes
inductively. In the scheduler, the expected service processed in
that interval, conditional on the past and the chosen rate of an
unfinished job, is
\(\E[\min\{\Exp(1),\tau\rho_i\}]=1-e^{-\tau\rho_i}\).
Summing expected increments gives \(\E[H_i(1)]\) as the matching
probability for vertex \(i\).

\begin{lemma}[Approximate sampling with fixed rates]\label{lem:discrete}
Suppose a \(K\)-interval policy in this observation model satisfies,
for each unfinished \(i\) at each boundary,
\begin{equation}
 \E[|\rho_i-V_i|\mid\law_j]\le \xi_i .
 \label{eq:perturb}
\end{equation}
Here \(V_i=Y_i(\widetilde Z)\) may be coupled to the randomness used to
choose the rates. The benchmark \(Y\) satisfies \eqref{eq:moment}.
Then
\begin{equation}
 \E[H_i(1)]\ \ge\
 \left(\cratio-\frac{6}{K}\right)\E[Y_i(Z)]-(e-1)\xi_i .
 \label{eq:rel}
\end{equation}
\end{lemma}
\begin{proof}
Put \(B_j=(1+\tau)^{K-j}-1\), \(b_j=B_{j+1}\), and
\(a_j=\tau(1+b_j)\), so \(B_j=b_j+a_j\).
Use the boundary potential
\[
 \Phi_j=H_i(t_j)+
 \one_{\{i\ \mathrm{unfinished\ at}\ t_j\}}
 \left(1-\exp[-B_j(H_i(t_j)+1)]\right).
\]
Its initial value is \(c_K=1-e^{-B_0}\) and its final value is \(H_i(1)\).
Consider an unfinished job and put \(v=H_i(t_j)+1\). Conditional on
\(\law_j\) and on the freshly chosen rate, its expected work during the
interval is \(1-e^{-\tau\rho_i}\). It survives with probability
\(e^{-\tau\rho_i}\) and then its service increases by \(\tau\rho_i\).
Substitution in the potential gives the exact expected decrease
\begin{equation}
 e^{-b_jv}\bigl(e^{-a_j\rho_i}-e^{-a_jv}\bigr).
 \label{eq:jump}
\end{equation}
The function \(x\mapsto e^{-a_jx}\) is \(a_j\)-Lipschitz for \(x\ge0\).
Replacing \(\rho_i\) in \eqref{eq:jump} by \(V_i\) costs at most
\(a_j\xi_i\) in conditional expectation. Use
\(e^{-a_jV_i}\le1-a_jV_i+a_j^2V_i^2/2\) and
\(1-e^{-a_jv}\le v(1-e^{-a_j})\) for \(v\ge1\). Since
\(a_j\ge1-e^{-a_j}\), the remaining expected decrease is at most
\[
 e^{-b_jv}(1-e^{-a_j})(v-\E[V_i\mid\law_j])
   +\frac{a_j^2}{2}\E[V_i^2\mid\law_j].
\]
For an unfinished job, the difference in parentheses is
\(\E[Z_i-Y_i(Z)\mid\law_j]\ge0\).
Since \(v\ge1\), the coefficient of this difference is at most
\(\alpha_j=e^{-b_j}(1-e^{-a_j})\).
The resulting upper bound on the decrease also holds for a completed job.
Its terminal service may be hidden by the observation model, but its
potential increment is identically zero.

Take expectations and sum over intervals. Use the nonnegative deficit and second-moment terms also on completed
coordinates, whose actual decrease is zero. In particular, we do not
require a relative second-moment bound conditional on survival.
The tower property replaces the
conditional deficit by \(1-\E[Y_i(Z)]\) and the conditional second moment
by \(\E[Y_i(Z)^2]\). The coefficients obey
\[
 \sum_j\alpha_j=c_K,\qquad
 \sum_j a_j=B_0\le e-1,\qquad
 \sum_j a_j^2
 =\frac{\tau^2((1+\tau)^{2K}-1)}{(1+\tau)^2-1}
 \le\frac{e^2-1}{2K}.
\]
Thus \(\E[H_i(1)]\ge(c_K-\sum_j a_j^2)\E[Y_i(Z)]-(e-1)\xi_i\).
Finally, \(K\log(1+1/K)\ge 1-1/(2K)\) yields
\(c_K\ge\cratio-e/(2K)\). Together with \(e<3\) this proves
\eqref{eq:rel}.
\end{proof}

\paragraph{A demand-dependent tie-breaking rule can fail.}
Fix \(K\) and suppose one universal type has rate \(R\). Use
\(m=K+\lceil e^{2R}\rceil\) vertices. Consider sampling the posterior as
above and using an offline optimum that puts all rate \(R\) on a
coordinate with largest sampled demand whenever that demand is at
least \(R\). It uses any offline optimum otherwise. On every interval
where the largest sampled demand reaches \(R\), at most one vertex can
be matched. Conditional on this having happened in all preceding
intervals, at least \(m-K\) vertices are still unmatched. Their
independent sampled residual demands exceed \(R\) with probability
\(e^{-R}\) each. Thus the probability of any interval with largest
sampled demand below \(R\) is at most \(K(1-e^{-R})^{m-K}\). The
expected reward is at most \(K+mK(1-e^{-R})^{m-K}=K+o(1)\) as
\(R\to\infty\). Meanwhile, for \(N\sim\Pois(R)\), the offline value
\(\E[\min\{N,m\}]\) is at least \(R-(R^2+R)/m\). The ratio tends to
zero. A fixed priority order supplies the moment bound that controls
this effect.

\paragraph{Loss from a finite number of intervals.}
The order \(1/K\) of the loss is attained by the ideal single-sample
policy, already on a single vertex. Give its sole type rate \(L\)
and consider the limit \(L\to\infty\). Along the path on which no
completion has yet occurred, write \(h_j\) for the service at \(t_j\).
The limiting recursion is \(h_{j+1}=(1+\tau)h_j+\tau E_j\), where
the \(E_j\) are independent \(\Exp(1)\) samples, and \(h_0=0\).
For a fixed sample sequence, noncompletion by time one has probability
\(e^{-h_K}\), since the actual demand is independent of the fresh
samples used along this path. For any fixed \(K\) the service caps at
rate \(L\) eventually have no effect on each such sample sequence,
which justifies the limit by bounded convergence. The survival
probability in the limit is
\[
 \E[e^{-h_K}]
   =\prod_{j=0}^{K-1}(1+a_j)^{-1}
   =e^{1-e}\left(1+\frac{e^2+2e-1}{4K}+O(K^{-2})\right).
\]
For the last equality, expand
\(\sum_j\log(1+a_j)=B_0-\tfrac12\sum_j a_j^2+O(K^{-2})\)
using \(B_0=e-1-e/(2K)+O(K^{-2})\) and
\(\sum_j a_j^2=(e^2-1)/(2K)+O(K^{-2})\). The offline value tends
to one, so the limiting ratio of the policy is smaller than
\(\cratio\) by \(\Theta(K^{-1})\).

\section{Explicit laws and finite precision}\label{sec:bits}

The interval index of an arrival at time \(t<1\) is \(\lfloor Kt\rfloor\).
The policy uses this index and the observed order. If the Poisson rates
are given in binary, the realized stream can itself be exponentially
long in the rate encoding. The running time measures the scheduled
flow computations and work per realized arrival.

Normalize weights so that the largest weight of a vertex with positive
neighboring rate is one, and give isolated vertices weight zero.
If there is no positive-weight vertex with
positive neighboring rate, \(\OPT=0\) and rejection suffices.
Choose a reachable weight-one vertex \(i_*\) and put
\[
 b=\tfrac12\min\{1,\Lambda(\{i_*\})\}.
\]
The probability of at least one arrival adjacent to \(i_*\) is
\(1-e^{-\Lambda(\{i_*\})}\ge b\), so \(\OPT\ge b\).
Fix a precision parameter \(\theta\in(0,1)\) and take
\(d\) to be the smallest nonnegative integer satisfying \(L2^{-d}\le\theta\).

\paragraph{The finite policy.}
Maintain the aggregate label rates as rational numbers. For each
unfinished job, sum its previous service budgets. For each completed
job, store the service at the start of its completion interval and
the budget in that interval. These are the shifts and truncation
parameters in the observation model of Section~\ref{sec:policy}.
At each boundary, draw one surrogate demand vector \(z'\) by
sampling its coordinates independently using the finite procedure below.
Solve one priority flow for \(z'\). Set the probabilities for completed
vertices to zero, and round each other label probability down to a
multiple of \(2^{-d}\). The unassigned mass gives null labels.
All routing probabilities are nonnegative and sum to at most one for
each type. Before the next boundary the policy uses one uniform \(d\)-bit
draw to route each arrival.

\begin{lemma}[Finite sampling of censored demands]\label{lem:finite-sample}
For every rational cap \(a\ge0\), there is a nonnegative dyadic
sample \(\bar E_a\) coupled to \(E_a\) so that
\(\E|\bar E_a-E_a|\le\theta\). Its bit length, randomness, and
computation are polynomial in the bit length of \(a\) and
\(\log(1/\theta)\). The same claim holds for \(a=\infty\), representing
an ordinary exponential, and \(a=0\), representing zero.
The exact draws at any finite \(a,a'\) can be coupled so that
\(|E_a-E_{a'}|\le |a-a'|\) almost surely.
\end{lemma}
\begin{proof}
For \(U\) uniform on \((0,1]\), use
\[
 E_a(U)=-\log\bigl(U+(1-U)e^{-a}\bigr),\qquad e^{-\infty}=0.
\]
This is the quantile representation of the truncated exponential.
Its derivative with respect to \(a\) is between zero and one, giving
the last assertion under a common \(U\). Also \(E_a(U)\le-\log U\),
so clipping the draw at \(R\) has expected error at most \(e^{-R}\).
The clipped negative logarithm has Lipschitz constant \(e^R\) on
\([0,1]\), with value \(R\) at zero. Use a \(D\)-bit upper rounding
of \(U\) and a dyadic approximation of \(e^{-a}\) within \(2^{-D}\)
in \([0,1]\). The error in the logarithm's argument is at most
\(2\cdot 2^{-D}\). Choose
\(R=\lceil\log_2(3/\theta)\rceil\) and
\(D=2R+\lceil\log_2(6/\theta)\rceil\), so that \(e^{-R}\) and
\(2e^R2^{-D}\) are at most \(\theta/3\) each.
These integers can be computed by comparing binary rationals with
powers of two.
Evaluate the clipped logarithm to another \(\theta/3\) of accuracy
with a nonnegative dyadic output.

If \(a\ge D+1\), zero already approximates \(e^{-a}\) to the needed
accuracy. Otherwise compute the Taylor polynomial at degree \(6(D+1)\)
by rational arithmetic, then round down on a grid of mesh \(2^{-D-1}\) and project to \([0,1]\). Indeed the Taylor
remainder at degree \(J\) is at most
\(a^{J+1}/(J+1)!\le(ea/(J+1))^{J+1}\), which is less than
\(2^{-D-1}\) at this degree. For the logarithm,
first rescale a positive argument by a power of two into \([1,2]\);
the series \(2\sum_{\ell\ge0}
((x-1)/(x+1))^{2\ell+1}/(2\ell+1)\) then converges geometrically,
including at \(x=2\) for the rescaling correction.
The rounded argument is at least \(2^{-D}\), so the rescaling uses
at most \(D\) shifts. It suffices to approximate each logarithm to
\(\theta/(6(D+1))\), clip to \([0,R]\), and round down with mesh
at most \(\theta/6\).
The dyadic output can use the same denominator for all jobs and
intervals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
Analyze the actual rational routing in the scheduler of
Section~\ref{sec:policy}, so its observation model uses the actual rates
after probability rounding. The conditional shifts and caps are known
exactly. Apply Lemma~\ref{lem:finite-sample} independently in each
coordinate to couple the demand vector with a fresh posterior draw.
Then \(\E[\norm{z'-\widetilde Z}_1\mid\law_j]\le m\theta\).
In view of \eqref{eq:stable} and the probability rounding,
\[
 \E[|\rho_i-Y_i(\widetilde Z)|\mid\law_j]\le (2m+1)\theta
 \qquad\text{for every unfinished }i.
\]
Indeed the probability rounding changes the true rate of any vertex by
at most \(\sum_S\lambda_S 2^{-d}=L2^{-d}\).
Take \(K\) to be the smallest power of two at least \(24/\ee\) and take
\(\theta=\ee b/(104m^2)\). Lemma~\ref{lem:discrete}, \eqref{eq:offline},
and \(0\le w_i\le1\) prove the claimed guarantee. More explicitly, the
loss from the interval estimate is at most \(\ee\OPT/4\), and the
remaining loss is at most \(2m(2m+1)\theta\le\ee b/4\).

For the complexity claim, use a minimum-cost flow algorithm polynomial
in the network size and the binary encoding length of the capacities
and costs. Choose an integral optimum after scaling. Let \(D_\lambda\) be the product of the
denominators of the explicitly listed input rates. Every interval
budget, each tracked sum of budgets, and each stored cap has
denominator dividing \(D_\lambda 2^d K\). Absolute values of those
quantities are at most \(L\). Adding a sampled dyadic demand with a
fixed denominator \(2^{D'}\) yields a common denominator dividing
\(D_\lambda 2^{d+D'} K\). Thus scaling capacities to integers makes
one polynomial-bit minimum-cost flow instance per interval.
The bit demand for the rounding is logarithmic in
\(1+L,1/b,1/\theta\). In particular, it is polynomial in the binary
input length and \(\log(1/\ee)\), including for a rate of size
\(2^{-s}\) given with an \(s+1\)-bit denominator.
\end{proof}

\section{A policy from samples of the arrival law}\label{sec:samples}

Now assume only that \(L\) is given and that independent samples are
available from the distribution of nonempty neighborhoods. In the
unweighted model \(\OPT\ge1-e^{-L}\ge b=\tfrac12\min\{1,L\}\).
Use \(K\) and \(\theta\) as in the explicit-law proof with this \(b\).
For \(N\) independent samples \(S_1,\ldots,S_N\), let
\begin{equation}
 \widehat\Lambda(A)=\frac{L}{N}\sum_{\ell=1}^N
 \one_{\{S_\ell\cap A\ne\varnothing\}}.
 \label{eq:emp}
\end{equation}
Hoeffding's inequality and a union bound over the \(2^m\) subsets give
\(\sup_A|\widehat\Lambda(A)-\Lambda(A)|\le\theta\) with probability at
least \(1-\ee/4\) for
\begin{equation}
 N\ \ge\ \frac{L^2}{2\theta^2}
     \left(m\log 2+\log(8/\ee)\right).
 \label{eq:sample-count}
\end{equation}
Here the good sample event is the stated uniform coverage bound.
One computable choice is the ceiling of
\(L^2(m+\lceil\log_2(8/\ee)\rceil)/(2\theta^2)\), which satisfies
\eqref{eq:sample-count} and has the asserted order.

\paragraph{Routings that apply to every type.}
A priority list is an ordered subset \(\sigma\) of the unfinished
vertices. Assign a request to the first vertex of \(S\) in the list, or
to a null label if the intersection is empty. When that label is already
matched in the current interval, reject the request.
Before any rejections due to such matches, the rate vector of a list
\(\sigma\) has entries
\[
 g^\sigma_{\sigma_\ell}=\Lambda(A^\sigma_\ell)-
                 \Lambda(A^\sigma_{\ell-1}),
 \qquad A^\sigma_\ell=\{\sigma_1,\ldots,\sigma_\ell\},
\]
and zero entries outside the list. The estimated rate vector \(\hat
g^\sigma\) uses \(\widehat\Lambda\). On the good sample event,
\(\norm{g^\sigma-\hat g^\sigma}_\infty\le2\theta\) for every list.
This estimate applies uniformly to mixtures of lists selected after
seeing the samples.

We next describe how to route a target in the empirical polymatroid.
Restrict to the unfinished vertices, and let \(x\) be a feasible
empirical rate vector on them. The empirical polymatroid is the convex
hull of the \(\hat g^\sigma\). For any linear objective, order the
positive coefficients decreasingly and use that priority list. Its
rate vector attains the maximum by the prefix rank argument of
Section~\ref{sec:flow}. Coefficients that are nonpositive can be omitted
by downward closure. Equality of all linear maxima gives the convex
hull assertion.

A short uniform mixture suffices. Starting with \(D_0=0\), at iteration
\(\ell\) choose a list whose empirical rate vector \(y_\ell\) minimizes
\(D_{\ell-1}\cdot y_\ell\), and set
\(D_\ell=D_{\ell-1}+y_\ell-x\). Each iteration uses one sort and a scan
of the samples. The convex hull assertion gives
\(D_{\ell-1}\cdot(y_\ell-x)\le0\). Since both vectors are nonnegative with
mass at most \(L\), we have
\(\norm{D_\ell}_2^2\le\norm{D_{\ell-1}}_2^2+4L^2\).
After \(M\) iterations,
\[
 \left\lVert M^{-1}\sum_{\ell=1}^M y_\ell-x\right\rVert_\infty
 \le 2L/\sqrt{M}.
\]
Choose \(M\) to be the smallest power of two at least
\(\max\{1,4L^2/\theta^2\}\). Drawing a uniformly random list for each
arrival gives empirical rate vector \(\widehat\rho\) within \(\theta\)
of \(x\) in every coordinate. Conditional on the list mixture, the first
labels under the true law give rates \(\rho\). On the good sample event,
\begin{equation}
 \norm{\rho-\widehat\rho}_\infty\le2\theta,\qquad
 \norm{\widehat\rho-x}_\infty\le\theta .
 \label{eq:rate-approx}
\end{equation}

\paragraph{The empirical policy.}
At each boundary, replace the cumulative budget and, when applicable,
the cap of the completion interval with their estimates from
\(\widehat\rho_i\). Draw the surrogate demands as in
Lemma~\ref{lem:finite-sample} with these estimated parameters. Compute
\(\widehat Y(z')\) from the empirical flow network on the surrogate
demands \(z'\). Set \(x_i=\widehat Y_i(z')\) for unfinished vertices
and zero otherwise, then compute the mixture for \(x\) above.
The coverage bounds imply feasibility of \(x\) in the restricted
empirical polymatroid. Every labeled match uses an actual neighbor.

\begin{proof}[Proof of Theorem~\ref{thm:oracle}]
Fix a training sample in the good sample event. For any history in the
auxiliary scheduler, \eqref{eq:rate-approx} bounds the error in the shift
by \(2\theta\) times the duration preceding that shift. For a completed
job, the cap has an additional error of at most \(2\tau\theta\).
These durations sum to at most one. Even if the estimated cap
is zero for an observed completion, the coupling uses the stipulated
point mass at zero for that estimate. The true posterior always
uses the actual rates of the chosen mixtures. By the cap coupling in
Lemma~\ref{lem:finite-sample}, shift and cap errors together
contribute at most \(2\theta\) to any demand coordinate.
Adding the sampling error gives
\(\E[\norm{z'-\widetilde Z}_1\mid\law_j]\le 3m\theta\).
By \eqref{eq:stable} and \eqref{eq:rate-approx},
\[
 \E[|\rho_i-Y_i(\widetilde Z)|\mid\law_j]
 \le (6m+5)\theta\le11m\theta
\]
for unfinished \(i\).
Lemma~\ref{lem:discrete} gives a competitive ratio of at least
\(\cratio-\ee/2\) conditional on any such sample. In fact the two
weighted-sum error bounds now are \(6\OPT/K\le\ee\OPT/4\) and
\((e-1)m(11m\theta)\le\ee b/4\).
The good sample event has probability at least \(1-\ee/4\); on its
complement the policy still earns nonnegative reward. The unconditional
ratio is at least \(\cratio-\ee\).

Substitution of \(\theta\) and \(b\) in \eqref{eq:sample-count}
gives the sample count in the theorem. At each boundary the algorithm
solves one flow on the empirical support and performs \(M\) sorts and
scans. The mixture uses a uniform dyadic draw per arrival. Its estimated
rates are rational with denominator dividing a common denominator of
\(L\) times \(NM\). Together with the interval budgets and sample precision,
this gives polynomial bit lengths throughout, by the same common
denominator argument as in Section~\ref{sec:bits}.
\end{proof}

\section*{AI use disclosure}

OpenAI Codex was used to select the research question, develop and
check the mathematical arguments, search and compare the literature,
and draft and revise the manuscript. The text was generated primarily
by AI. No part of the contribution has been checked and
understood by a human as of this version.

\paragraph{License.}
This work is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.

\appendix
\section{Offline Poisson--exponential equality}\label{app:offline}

We give the vertex-weighted consequence of the offline duality
of D\"utting, Feldman, and Molina~\cite{DFM26}. For a fixed subset \(A\)
of offline vertices, let \(N(B)\) count the arrivals with a neighbor in
\(B\subseteq A\). By max-flow min-cut, the maximum matching size to \(A\)
is \(|A|-D_N\), where \(D_N=\max_{B\subseteq A}(|B|-N(B))\).
Equation~\eqref{eq:rank} gives the analogous \(r_Z(A)=Z(A)-D_Z\)
with \(D_Z=\max_{B\subseteq A}(Z(B)-\Lambda(B))\).
We show \(\E D_Z=\E D_N\).

For a supermodular function \(d\) with \(d(\varnothing)=0\) and
threshold \(u\ge0\), form the family \(\mathcal A=\{B:d(B)>u\}\).
The alternating sum over its nonempty strict chains, with a chain of
size \(k\) counted with sign \((-1)^{k-1}\), is
\(\one_{\{\mathcal A\ne\varnothing\}}\).
To prove this when \(\mathcal A\) is nonempty, choose \(B_*\) maximizing
\(d\). Supermodularity and maximality give \(d(B\cup B_*)\ge d(B)\).
Delete the vertices \(B\) of the family that omit \(B_*\), in
decreasing order of cardinality. At the moment \(B\) is deleted,
\(B\cup B_*\) can be inserted in every remaining chain containing
\(B\) that lacks \(B\cup B_*\). Toggling \(B\cup B_*\) pairs all chains
containing \(B\) with opposite signs. The remaining family has
\(B_*\) as its least element. Another toggle leaves just the
singleton chain of \(B_*\), of sign \(+1\).

For any chain \(B_1\subsetneq\cdots\subsetneq B_k\) of nonempty sets,
let \(\Pi\) be a rate-one Poisson process. The nested sums \(Z(B_j)\)
have the joint law of its \(|B_j|\)-th event times. Hence the joint
event \(Z(B_j)-\Lambda(B_j)>u\) for all \(j\) has probability
\[
 \Prb\!\left(N(B_j)+X<|B_j|\text{ for all }j\right),
 \qquad X\sim\Pois(u)\ \text{independent of }N .
\]
Indeed along the chain the counts of \(\Pi\) at times \(u+\Lambda(B_j)\)
decompose into its count by time \(u\) and independent increments
over disjoint subsequent intervals. The latter have the joint law of the
increments defining \(N(B_j)\).
Both deficit functions of sets are supermodular, as \(\Lambda\) and
the realized \(N\) are coverage functions. Applying the chain identity
and averaging over \(X\) therefore gives
\(\Prb(D_Z>u)=\Prb(D_N>\Pois(u))\).
For any integer \(a\ge0\),
\(\int_0^\infty\Prb(\Pois(u)<a)\,du=a\),
by the mean time to the \(a\)-th event, with value zero for \(a=0\).
Integrating proves the equality of expectations.

For arbitrary nonnegative vertex weights, solve the Poisson-count
matching with capacities \(N_S\) and unit vertex caps. Its optimum
has the same prefix-rank formula as in \eqref{eq:priority},
using the realized coverage \(N\). Integral capacities admit
integral maximum flows, and a routed greedy vector is a matching.
The expected matching prefix ranks and \(\E r_Z(A_i)\) agree by the
preceding proof. Summation by parts gives \eqref{eq:offline}.

\section{Transfer to a fixed arrival count}\label{app:iid}

We recall the transfer of~\cite[Lemma 5.1]{DFM26} and verify that its
simulation uses polynomial work. Denote by \(\OPT_k\) the
expected offline reward on \(k\) draws from the law. For integers
\(0\le\ell\le k\), \(k>0\), uniform subsampling of an offline matching
gives \(\OPT_\ell\ge(\ell/k)\OPT_k\), and \(\OPT_k\) is nondecreasing.
If \(Q\sim\Pois(n)\) and \(p_n=\Prb(Q=n)\), the Poisson probability
recursion gives \(\E\pos{Q-n}=\E\pos{n-Q}=np_n\).
Consequently the Poisson benchmark at total rate \(n\), including
empty requests, is at least \((1-p_n)\OPT_n\).

Sample \(Q\) and the interval indices of its ordered virtual arrivals before processing the
real arrivals. For \(Q\le n\), feed the first \(Q\) real types to the
Poisson algorithm and ignore the rest. If \(Q>n\), sample a uniform
\(n\)-subset of virtual positions for the real arrivals and place
independent synthetic draws from the same law in the other positions.
The simulated policy uses only the virtual interval indices and type history.
Drop its synthetic matches from the final output. An arriving real
request is processed after any preceding synthetic requests, so the
output is online and feasible. Conditional on \(Q=k>n\), the type
sequence given to the simulated policy is i.i.d.\ and independent of the
position labels. The expected simulated reward lost from synthetic
requests is therefore at most \((1-n/k)\OPT_k\).
Using \(\OPT_k\le(k/n)\OPT_n\), the average loss is at most
\(p_n\OPT_n\).

For the finite simulation, normalize the weights as in
Section~\ref{sec:bits}. The same \(b\) for rates \(n\nu\), where
\(\nu\) is the probability law, lower bounds \(\OPT_n\).
This follows from \(1-(1-p)^n\ge 1-e^{-np}\) at the selected vertex.
Assume \(b>0\), since the zero-reward case is immediate.
Truncate \(Q\) at a polynomial cutoff, replacing the tail by a zero
virtual count. In detail, to achieve total variation at most
\(\delta\) in the joint simulation law, choose a cutoff
\(J=\lceil 2n+\log_2(4/\delta)+2\rceil\), so
\(\Prb(Q>J)\le e^n2^{-J}<\delta/4\).
For each of the \(J+1\) Poisson probabilities, compute a nonnegative
rational lower bound within \(\delta/(8(J+1))\), then round it down
with dyadic mesh at most \(\delta/(8(J+1))\). This loses at most
\(\delta/4\) in total mass. Assign leftover mass to zero.
Their computation has polynomial bit complexity from
\(e^{-n}n^k/k!\), using absolute precision
\(2^{-O(n+\log(J/\delta))}\) for \(e^{-n}\). Indeed \(n^k/k!\le e^n<2^{2n}\), so a
lower approximation of \(e^{-n}\) within
\(2^{-2n}\delta/(8(J+1))\) suffices. A Taylor approximation with a
certified remainder as in Lemma~\ref{lem:finite-sample} gives this
bound by subtracting the remainder bound and clipping at zero.
Conditional on the count, sorting independent uniform draws from
\(\{0,\ldots,K-1\}\) generates exactly the interval indices of
the ordered virtual arrivals. The simulation retains position order
when indices agree. Sequential rational choices generate the
uniform subset of real positions and the independent synthetic types.
Round these choices with a per-choice total variation error at most
\(\delta/(4J)\), giving aggregate error at most \(\delta\) by coupling.
The necessary number of bits is polynomial, and the coupled reward
changes by at most \(m\delta\) in expectation. There are at most \(J\) subset decisions and at
most \(J\) synthetic draws. For a rational distribution on \(s\)
outcomes, rounding down all probabilities on a dyadic grid of mesh
at most \(\delta/(4Js)\) and assigning the residual to an outcome of positive probability
suffices for each decision. Forced choices are preserved, so the
subset always has the required size. Thus the two sets of decisions together
cost at most \(\delta/2\) in total variation.

Run Theorem~\ref{thm:explicit} with accuracy \(\ee/2\) and set
\(\delta=\ee b/(2m)\). Combining the benchmark comparison, deletion
loss, and simulation error gives
\[
 \ALG_n\ge\left((\cratio-\ee/2)(1-p_n)-p_n-\ee/2\right)\OPT_n
 \ge \left(\cratio-\ee-(1+\cratio)p_n\right)\OPT_n.
\]
Finally \(p_n\le(2\pi n)^{-1/2}\) by Stirling's bound.
This proves Corollary~\ref{cor:iid}.

\end{document}